\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=23.5mm,bottom=24.5mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Joint Integer Marginals and Nilpotency Class in Finite Subdirect Products},
 pdfsubject={Sharp marginal orders through nilpotency class three},
 pdfkeywords={finite group, integer marginal, nilpotency class, free Burnside group, polarization}}
\newcommand{\runningtitle}{Joint Integer Marginals and Nilpotency Class}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem*{mainC}{Theorem C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathcal T}
\newcommand{\ev}{\varepsilon}
\newcommand{\sd}{\leq_{\rm sd}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\begin{document}
\title{Joint Integer Marginals and Nilpotency Class\\in Finite Subdirect Products}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let $H\le G_1\times\cdots\times G_n$ with all groups finite. A tuple passes
the test of order $a$ if one signed integer combination of elements
of $H$ has the same point marginals as the tuple on every set of
at most $a$ coordinates. We prove that order $c$ suffices for
membership in $H$ when $H$ has nilpotency class at most $c$.
This is sharp for $c=1,2,3$. In class three we construct a group
of exponent three for which exactly three cosets pass the pair
test. The example uses $256$ copies of the free Burnside group
$B(3,3)$ and also works with $128$ factors isomorphic to $B(3,3)^2$.
The failure disappears under every proper coordinate projection.
We certify it by two lists of length $64$ with equal integer pair
counts and different values of a cubic over $\F_3$. In general,
passing the test is equivalent to finding lists in $H$ and the
target coset with matching marginals and length coprime to $|H|$.
For ambient groups of class at most $c$, we give a sharp bound
in terms of the index on the number of polynomial integrality
conditions of degree at most $c$ needed for membership.
\end{abstract}


\section{How many coordinates must be tested together?}

Consider the even-parity subgroup of $\F_2^n$, with $n\ge2$.
Every assignment on a proper subset of coordinates extends to
an even word. Yet the singleton marginals of an odd word cannot
come from one signed integer combination of even words. Summing
the prescribed counts of ones over the coordinates gives an odd
integer. Each contributing word adds an even integer, regardless
of the sign of its coefficient.

We ask how far such a test can go for nonabelian groups. In
particular, if the same integer coefficients give the correct
counts on every pair, must the specified tuple belong to the
group? The answer changes between nilpotency classes two and three.
In the example at the boundary, a tuple outside the subgroup
can be matched on each proper coordinate set by a member that
may depend on the set.
Even so, testing triples with common coefficients detects it.

\subsection{The test and its order}

Let $G=\prod_{i=1}^nG_i$ be a product of finite groups with
$n\ge1$, and let $H\le G$. Write $G_J=\prod_{i\in J}G_i$ and
$\pi_J:G\to G_J$ for projection, and put
$\mathcal J_a=\{J\subseteq\{1,\ldots,n\}:1\le |J|\le a\}$.
For a commutative ring $R$ and finite group $U$, write $[u]$ for
the basis element of the group ring $R[U]$ indexed by $u$.

For $a\ge1$, define $\T_a(H)$ to consist of the $t\in G$ admitting
a solution to
\begin{equation}\label{test}
 \sum_{h\in H}n_h[\pi_J h]=[\pi_J t]\quad\text{in }\Z[G_J]
 \quad(J\in\mathcal J_a),\qquad n_h\in\Z .
\end{equation}
There is one unknown per element of $H$, shared by all the equations.
Negative coefficients are allowed. Summing the coefficients in any
equation gives $\sum_h n_h=1$. Write $\T_{a,M}(H)$ for the same
test over $\Z/M\Z$, where $M\ge2$. The order counts coordinates,
independently of the sizes of the factors.

All these sets are groups. Indeed multiplication of lifts in the
group ring lifts products, and $[h]\mapsto[h^{-1}]$ lifts inverses.
If $H^{[a]}$ denotes the set of tuples whose projections on each
$J\in\mathcal J_a$ occur in $\pi_J H$, then
\[
 H\le\T_a(H)\le\T_{a,M}(H)\le H^{[a]} .
\]
The last inclusion follows by looking at the coefficient of the
specified basis vector. Thus one may replace each $G_i$ by $\pi_iH$.
When all these images are the full factors, write $H\sd G$ and
call $H$ subdirect.

\subsection{Results}

Use the lower central series $\gamma_1(G)=G$,
$\gamma_{j+1}(G)=[\gamma_j(G),G]$. Let $w(c)$ be the least positive
order sufficient for \eqref{test} to characterize membership for
every finite subdirect product $H$ with $\gamma_{c+1}(H)=1$.
The number of factors is unrestricted.

\begin{mainA}[Sharp orders through class three]
For $c\ge1$,
\[
 w(c)\le c,\qquad w(1)=1,\qquad w(2)=2,\qquad w(3)=3 .
\]
The same bounds and equalities hold for the test modulo $|H|$
on groups with $|H|>1$. For every finite $H\le G$ and $a\ge1$,
\begin{equation}\label{central}
 \T_a(H)\le H\gamma_{a+1}(G)
          =H\Bigl(\prod_i\gamma_{a+1}(G_i)\Bigr).
\end{equation}
\end{mainA}

Thus any discrepancy that survives order $a$ can be represented
by an element of $\gamma_{a+1}(G)$. If $H$ has class at most
$a+1$, replace the factors by $\pi_iH$. The representatives are
then central in $\prod_i\pi_iH$. In particular $H$ is normal in
$\T_a(H)$, even if it is not normal in $G$.

\begin{mainB}[An exact pair-test failure at exponent three]
Let $B=B(3,3)$ be the free group of exponent three on three
generators. There is a subdirect product $H\sd G=B^{256}$ of
class and exponent three such that
\begin{equation}\label{failure}
        \T_2(H)=H\gamma_3(G),\qquad \T_2(H)/H\cong\Z/3\Z .
\end{equation}
For every nonempty proper coordinate set $J$,
\begin{equation}\label{projection}
           \T_2(\pi_J H)=\pi_JH=\pi_J\T_2(H).
\end{equation}
There is a partition into $128$ pairs such that these statements
also hold when each pair is treated as one coordinate with factor
$B^2$. In either description, taking $m$ copies of the construction
and grouping them by coordinate gives
$\T_2(H_m)/H_m\cong(\Z/3\Z)^m$ for all $m\ge1$.
\end{mainB}

Here $\T_2(\pi_J H)$ uses only the coordinates in $J$.
Thus every proper projection has an exact pair test, while the
full test admits two extra cosets. Grouping changes the test.
Two of the new coordinates involve four of the original factors,
so the assertion for $128$ coordinates requires its own proof.

Our proofs use two complementary descriptions of \eqref{test}.
For $i\in\{1,\ldots,n\}$ and $g\in G_i$, put
$X_{i,g}(t)=\mathbf 1_{\{t_i=g\}}$. A list may contain repeated
entries. Equality of its projections with those of another list
means equality of multisets, including all multiplicities.

For a positive integer $D$ let
$\mu(D)=\max_{p\ {\rm prime}}\nu_p(D)$, where $\nu_p$ is
the $p$-adic valuation. In particular $\mu(1)=0$.

\begin{mainC}[Polynomial and list criteria]
Let $H\le G$, $a\ge1$ and $t\in G$. The following are equivalent.
\begin{enumerate}
\item $t\in\T_a(H)$.
\item Every rational polynomial in the indicators $X_{i,g}$ of
total degree at most $a$ that takes integer values on $H$ also
takes an integer value at $t$.
\item There are lists in $H$ and $Ht$ of the same positive length
coprime to $|H|$ whose projections agree on all $J\in\mathcal J_a$.
\end{enumerate}
If $G$ has class at most $c\ge1$, membership in $H$ is given
by at most $\mu([G:H])$ polynomial integrality conditions of
degree at most $c$. For every index $D$ this bound is attained
for $c=1$ with three abelian factors.
\end{mainC}

For instance, at index $12=2^2\cdot3$ two conditions suffice. Section~\ref{upper} constructs the polynomials by
successive corrections in a free nilpotent group.
Section~\ref{lists} proves the list criterion, which lets us
certify passage without writing a coefficient for every element
of $H$. Section~\ref{binary} illustrates it in class two.
Sections~\ref{transfersec} and~\ref{construction} turn a cubic
separating two lists into a homomorphism with kernel $H$.

\subsection{Relation to prior work}

Li \cite[Propositions~2.1, 3.3 and 9.1]{Li} studies the
single-coordinate test, proves a three-block bound and compares
the integer test with reduction modulo $|H|$. That work gives
class-two examples where singletons fail. It also notes that for
a finite $p$-group of class less than $p$ the singleton test is
exact by the Lazard correspondence \cite[Section~2]{Li}.
For $p=3$, Theorem~B shows that even the pair test can fail
at the first class outside this range. We include proofs of the earlier
bounds we use to keep the argument self-contained.

Mal'cev coordinates have long been used for constructive subgroup
membership in nilpotent groups, as in \cite[Section~3.2]{MMNV}.
Our degree is measured in indicators of the original factors. This
choice links integrality to the number of coordinates in a marginal.
We use the classical Magnus--Witt theorem in the formulation of
Chapman and Efrat \cite[Eq.~(2.3)]{CE}. The local group in
Theorem~B is classical \cite{LW}. The problem is to arrange many
copies so that pair counts agree across distinct cosets.

Integer linear systems also occur in relaxations of constraint
satisfaction problems \cite{BG,LP}. There the variables can be
indexed by partial assignments and equations enforce consistency
on overlaps. For the related question of a consistency level for
fixed group languages and bounded constraint arity, see the
discussion in \cite[Remark~2.7]{Goel}. In \eqref{test} the columns
are already global elements of a given subgroup and the target is
fixed in advance. The order bounds here make no assertion about
the running time or completeness of a constraint satisfaction
algorithm.

The closest comparison for class two is Gkantzounis
\cite[Section~2 and Theorems~3.11 and X.3]{Gk}. In that work a
saturated level counts vertices of a diagram, including vertices
whose domains are entire constraint relations. In \eqref{test}
the order counts original coordinates. Nevertheless the word
construction of \cite[Lemma~X.2]{Gk} gives another proof of our
class-two upper bound, as we explain in Section~\ref{oldword}.
We therefore make no separate novelty claim for that case.

\section{Integrality and the lower central series}\label{upper}

\subsection{Duality for the marginal lattice}

Let $v_a(t)=([\pi_Jt])_{J\in\mathcal J_a}$ and put
$E_a=\bigoplus_{J\in\mathcal J_a}\Z[G_J]$. The vectors $v_a(h)$,
$h\in H$, generate a lattice $L_a\le E_a$. Test \eqref{test}
asks whether $v_a(t)\in L_a$.

\begin{proposition}\label{dual}
Conditions \textup{(i)} and \textup{(ii)} of Theorem~C are equivalent.
\end{proposition}
\begin{proof}
Every coordinate of $v_a(t)$ is a product of at most $a$
indicators. Conversely, on $G$ a monomial of degree at most $a$
is zero if it requires incompatible values at one coordinate.
Otherwise it is the indicator of a block assignment, after repeated
factors are removed. The constant function is the sum of the
indicators on one coordinate. Thus these polynomials, evaluated on
$G$, are exactly the rational linear functionals on $v_a(t)$.

A vector of $E_a$ belongs to $L_a$ precisely when every rational
linear functional integral on $L_a$ is integral on the vector.
Indeed choose a basis of $L_a$ and extend it to a basis of
$E_a\otimes\Q$. The first coordinates must be integers and the
remaining coordinates must vanish, as one may take arbitrary
rational multiples of the latter. This proves the assertion.
\end{proof}

For instance, if an odd word is tested against the even-parity
subgroup, the separating polynomial is $\tfrac12\sum_i X_{i,1}$.
The next theorem constructs such conditions without knowing a
missing tuple in advance.

\subsection{Collecting one degree at a time}

\begin{theorem}\label{magnus}
Let $G$ have nilpotency class at most $c\ge1$ and let $H\le G$.
There are rational polynomials $P_1,\ldots,P_b$ in the
single-coordinate indicators, of total degree at most $c$, such that
\begin{equation}\label{conditions}
 t\in H\quad\Longleftrightarrow\quad
       P_j(X(t))\in\Z\quad(1\le j\le b).
\end{equation}
One can take $b\le\mu([G:H])$.
\end{theorem}
\begin{proof}
For each pair $(i,g)$ take a free letter $s_{i,g}$ mapping to the
element of $G$ having $g$ in position $i$ and identities elsewhere.
This surjection factors through the free nilpotent group $F$ of
class at most $c$ on the letters. Let $K$ be the inverse image
of $H$ in $F$. In the associative ring on noncommuting letters
$Y_{i,g}$ over $\Z$, discard terms of degree greater than $c$.
The Magnus--Witt theorem \cite[Eq.~(2.3)]{CE} identifies $F$
with the group generated by $1+Y_{i,g}$ in the units of this
truncated ring. In fact the kernel on the ordinary free group is
its $(c+1)$st lower central subgroup. This is the only group
embedding needed in the argument.

Write $F_r$ for the elements of $F$ whose positive terms below
degree $r$ vanish. Thus $F_1=F$ and $F_{c+1}=1$. Taking the
homogeneous term of degree $r$ defines a homomorphism $d_r$ from
$F_r$ to the free abelian group $N_r$ of degree-$r$ words with
integer coefficients, with kernel $F_{r+1}$. In particular $F_r$
is normal in $F$ by the degree filtration. Put
\[
 U_r=d_r(F_r),\qquad \Lambda_r=d_r(K\cap F_r).
\]
Since $K$ has finite index in $F$, the subgroup $K\cap F_r$
has finite index in $F_r$. Thus $\Lambda_r$ has finite index in
$U_r$. Choose a Smith basis
$e_{r,j}$ of $U_r$ so that $v_{r,j}=d_{r,j}e_{r,j}$ form a basis
of $\Lambda_r$, with $d_{r,j}$ positive integers. Lift $v_{r,j}$
to $k_{r,j}\in K\cap F_r$. Write $\ell_{r,j}$ for the rational
coordinate functions with respect to the $v_{r,j}$ on their span,
extended linearly to $N_r\otimes\Q$.

Use commuting variables $X_{i,g}$ for the coefficients.
The following recursion is in the truncated ring with coefficients
in $\Q[X]$. Fix the order in each product and set
\begin{align}
 W_1(X)&=\prod_{i,g}(1+X_{i,g}Y_{i,g}),\notag\\
 P_{r,j}(X)&=\ell_{r,j}\big((W_r(X))_{[r]}\big),&
 W_{r+1}(X)&=W_r(X)\prod_j k_{r,j}^{-P_{r,j}(X)}.
 \label{recursion}
\end{align}
Here $[r]$ selects the homogeneous component of degree $r$ in the
$Y$ letters. For $k=1+D\in F_r$ the power is defined by
\[
          k^{-P}=\sum_{h=0}^{\lfloor c/r\rfloor}
                          \binom{-P}{h}D^h .
\]
It is an ordinary group power whenever $P$ takes an integer value.
In every $W_r$, the coefficients in $Y$-degree $d$ have
$X$-degree at most $d$. This holds initially. If it holds at stage
$r$, then $\deg P_{r,j}\le r$, the binomial coefficient has degree
at most $rh$, and $D^h$ starts in degree at least $rh$.
Multiplication preserves the bound.

Evaluate at $X(t)$. The first product selects precisely the
letter $s_{i,t_i}$ for each $i$, so the initial word belongs to
$F$ and maps to $t$. As long as the preceding tests have passed,
$W_r(X(t))\in F_r$. Its leading component lies in $U_r$. It belongs
to $\Lambda_r$ exactly when all the $P_{r,j}$ are integral there.
In that case \eqref{recursion} cancels the degree-$r$ term by right
multiplication by elements of $K$, without changing membership in
$K$. If some coordinate is nonintegral, the residual word is outside
$K\cap F_r$, so $t\notin H$. After success at every stage the
residual word is the identity. This proves the equivalence in \eqref{conditions} for the full
list of $P_{r,j}$.

It remains to count conditions. For each $r$ we have
\[
 \prod_j d_{r,j}=[U_r:\Lambda_r]
    =[F_r:(K\cap F_r)F_{r+1}]=[KF_r:KF_{r+1}].
\]
For the last equality, $F_r\cap KF_{r+1}=(K\cap F_r)F_{r+1}$
and both $F_r$ and $F_{r+1}$ are normal in $F$. Multiplying over
$r$ gives $\prod_{r,j}d_{r,j}=[F:K]=[G:H]$. No normality of
$K$ is needed.

Choose a common multiple $D_0$ of all $d_{r,j}$ that also clears
all coefficients of all $P_{r,j}$. For each prime $p\mid d_{r,j}$,
form the test polynomial
\[
                Q_{r,j,p}=\frac{D_0}{p^{\nu_p(D_0)}}P_{r,j}.
\]
On every tuple its value has denominator a power of $p$.
Once the preceding stages have passed,
$P_{r,j}(X(t))\in d_{r,j}^{-1}\Z$, since the leading component
lies in $U_r$. Hence its integrality is equivalent to integrality
of these $Q_{r,j,p}$ for $p\mid d_{r,j}$. For $d_{r,j}=1$ no
test is needed. We keep every correction in \eqref{recursion}.

List the $Q_{r,j,p}$ separately for each $p$. Sum the first
polynomials on all lists, then the second polynomials, and so on,
padding with zeros. Each sum is integral exactly when every
summand is integral, since the denominators are pairwise coprime.
This last step holds on all tuples, even those failing an earlier
stage. The sums thus enforce the original conditions by induction.
Their number is at most
\[
       \max_p \#\{(r,j): p\mid d_{r,j}\}
             \ \le\ \max_p \nu_p([G:H]).
\]
Their degrees are still at most $c$.
\end{proof}

\begin{corollary}\label{bound}
Inclusion \eqref{central} holds, and $w(c)\le c$.
\end{corollary}
\begin{proof}
Project \eqref{test} to the product of $G_i/\gamma_{a+1}(G_i)$.
The projected tuple lies in the projected subgroup by
Proposition~\ref{dual} and Theorem~\ref{magnus}. Pulling back gives
\eqref{central}. If $H$ is subdirect of class at most $c$, each
$G_i$ is a quotient of $H$, so $\gamma_{c+1}(G)=1$.
\end{proof}

\subsection{Sharpness of the number of conditions}

\begin{proposition}\label{sharpcount}
For every positive integer $D$ there is a finite abelian group
$A$ of order $D$ such that the subgroup
\[
       H=\{(x,y,z)\in A^3:x+y+z=0\}
\]
requires exactly $\mu(D)$ integrality conditions of degree at most
one. It is subdirect of index $D$.
\end{proposition}
\begin{proof}
Take $A=\prod_{p\mid D}\F_p^{\nu_p(D)}$ as an additive group.
The sum map is onto, every two coordinates can be prescribed,
and the upper bound follows from Theorem~\ref{magnus}.

Reduce a degree-one polynomial integral on $H$ modulo $\Z$.
Its value at the origin is zero modulo $\Z$, so the resulting
function can be written $f(x)+g(y)+h(z)$ with each summand
vanishing at zero and taking values in $\Q/\Z$. On $H$,
\[
              f(x)+g(y)+h(-x-y)=0 .
\]
Setting $y=0$ and then $x=0$ gives $f=g$ and $h(-x)=-f(x)$.
Substitution shows that $f$ is additive and $h=f$. Thus each
condition tests a single character on $x+y+z$. On the summand
$\F_p^{\nu_p(D)}$, this character takes values in the order-$p$
subgroup of $\Q/\Z$ and supplies at most one linear equation.
The characters must have trivial common kernel, which requires
at least $\nu_p(D)$ conditions for every $p\mid D$.
For $D=1$ no conditions are needed.
\end{proof}

For $D=12$ take $A=\F_2^2\times\F_3$. Let $s_1,s_2,s_3$
be the ordinary integer sums of the three inputs in the respective
components, using least nonnegative representatives. Each is
linear in the single-coordinate indicators. The two conditions
are
\[
          \tfrac12 s_1+\tfrac13 s_3\in\Z,
          \qquad \tfrac12 s_2\in\Z .
\]
The first tests two components at once because $2$ and $3$ are
coprime.

\subsection{The class-two case via an earlier word construction}\label{oldword}

Suppose $H$ has class at most two and $t\in\T_2(H)$ with lift
$(n_h)_{h\in H}$. The following reduction to
\cite[Lemma~X.2]{Gk} explains the overlap with the class-two
rounding argument. It avoids both the free group filtration and
any restrictions on the exponent.

On the group $V=\Z^H$ of integer-valued functions put
\[
       \lambda(f)=\sum_h n_h f(h),\qquad
       S(f,g)=\lambda(f)\lambda(g)-\lambda(fg).
\]
Let $U$ be the intersection of $V$ with the rational span of the
single-coordinate indicators restricted to $H$. Equation
\eqref{test} for singletons and pairs says precisely that
$S$ vanishes on all pairs of these indicators and that
$\lambda(X_{i,u}|_H)=\mathbf 1_{\{u=t_i\}}$. Consequently
$S|_{U\times U}=0$. Moreover $S(1,f)=0$ and $S(f,f)$ is even,
since $f^2\equiv f$ pointwise modulo two.

The subgroup $U$ is saturated and contains the primitive constant
function $1$. Extend $1$ to a basis of $U$ and then to one of
$V$. In this ordered basis take the upper triangular part of $S$
with its diagonal halved, as in \cite[Lemma~X.1]{Gk}. The resulting
integral bilinear form $M$ satisfies
\[
  M+M^{\mathsf T}=S,\qquad M(1,-)=M(-,1)=0,\qquad M|_{U\times U}=0 .
\]
Write $m_{hk}=M(\delta_h,\delta_k)$ in the point basis. Its row
and column sums are zero, $m_{hh}=\binom{n_h}{2}$, and
$m_{hk}+m_{kh}=n_h n_k$ for $h\ne k$.

For any ordering of $H$, the class-two word of \cite[Lemma~X.2]{Gk}
takes the value
\[
           \Bigl(\prod_h h^{n_h}\Bigr)
           \prod_{h<k}[h,k]^{-m_{kh}}\quad\text{in }H.
\]
That lemma states that identifying inputs pushes the coefficients
forward by summing over fibers, in each of the two slots for the
matrix. In coordinate $i$ the pushed exponents are the point mass
at $t_i$. Each pushed matrix entry is
$M(X_{i,u}|_H,X_{i,v}|_H)=0$. The word thus projects to $t_i$
for every $i$, proving $t\in H$.

\section{From integer coefficients to two lists}\label{lists}

\subsection{Integral lifting from compatible marginals}

Consider any nonempty finite family of quotients
$\phi_i:H\to Q_i=H/K_i$, indexed by $i\in I$. Use the same
symbols for their group-ring maps. Let
\[
 E=\bigoplus_{i\in I}\Z[Q_i],\qquad
 A:\Z[H]\longrightarrow E,\quad A(b)=(\phi_i(b))_i .
\]
Call $m=(m_i)\in E$ compatible if for every $i,j$ the two images of
$m_i,m_j$ in $\Z[H/(K_iK_j)]$ coincide. All vectors in $\im A$
are compatible.

\begin{lemma}[\protect{\cite[Proposition~2.1]{Li}}]\label{average}
For $K_*=\prod_{i\in I}K_i$ and every compatible $m$ one has
$|K_*|m\in\im A$.
\end{lemma}
\begin{proof}
For $\varnothing\ne S\subseteq I$ let $K_S=\prod_{j\in S}K_j$.
The images of the $m_j$ for $j\in S$ in $\Z[H/K_S]$ agree.
Lift their common image to $z_S\in\Q[H]$ by distributing the
coefficient of each coset equally over its $|K_S|$ elements.
For every $i$ one has
\[
                  \phi_i(z_S)=\phi_i(z_{S\cup\{i\}}).
\]
Indeed the image of a uniform distribution on a $K_S$-coset
is uniform on the corresponding $K_SK_i/K_i$-coset. It follows
by cancellation, pairing sets that differ by $i$, that
\[
       z=\sum_{\varnothing\ne S\subseteq I}(-1)^{|S|+1}z_S
       \quad\text{satisfies}\quad \phi_i(z)=m_i .
\]
All denominators divide $|K_*|$.
\end{proof}

\begin{corollary}\label{modular}
For the block maps $\pi_J|_H$, put
$K_*=\prod_{J\in\mathcal J_a}\ker(\pi_J|_H)$.
If $M\ge2$ is divisible by $|K_*|$, then
$\T_{a,M}(H)=\T_a(H)$. In particular one may take $M=|H|$
when $|H|>1$.
\end{corollary}
\begin{proof}
For a passing tuple, identify each block image with the corresponding
quotient of $H$. The tuple $m$ of target point masses is compatible
over $\Z$, since its images agree modulo $M$ and distinct basis
vectors remain distinct. Choose integral representatives $b$ for
the modular solution and write $m-A(b)=Mu$. The vector $u$ is
compatible because the additive groups $\Z[H/(K_iK_j)]$ are torsion-free. Apply Lemma~\ref{average} to lift $Mu$ integrally.
The reverse inclusion is reduction.
\end{proof}

\subsection{A coprime length criterion}

Given $t_i\in Q_i$, a pair of lists in $H$ of equal length can
be written as $b_0,b\in\Z[H]$ with nonnegative coefficients.
We ask for
\begin{equation}\label{twoLists}
             \phi_i(b_0)=\phi_i(b)[t_i]\qquad(i\in I).
\end{equation}
The next lemma allows $b_0,b$ to have signed coefficients.
The integer $M$ here is their common sum, independent of the
modulus used in Corollary~\ref{modular}.

\begin{lemma}\label{coprime}
Suppose \eqref{twoLists} holds with common coefficient sum $M$.
Put $m=([t_i])_i$, $r=|I|$ and $x=m+\im A\in E/\im A$.
If $m$ is compatible, then
\[
                    M^{\max(r-2,0)}x=0 ,
\]
where the zeroth power is 1. If $\gcd(M,|H|)=1$, then $m$ is
automatically compatible and belongs to $\im A$.
\end{lemma}
\begin{proof}
Assume compatibility. For $r=1$ a target always lifts. For $r=2$
the two cosets meet, since their representatives agree modulo
$K_1K_2$. In both cases $x=0$.

For $r\ge3$, put $y=M^{r-3}x$. View $E/\im A$ as a left
$\Z[H]$-module by translation. Upon deleting any map $i$,
the remaining entries of $M^{r-3}m$ have a simultaneous integral
lift by induction. Subtracting its image gives a representative
of $y$ supported only at $i$. Thus $K_i$ fixes $y$. This works
for every $i$, so $K_*$ fixes $y$.

By compatibility the $t_i$ have a common image $q$ in $H/K_*$.
For $c\in H/K_*$, let $b_c$ be the part of $b$ supported on
$c$. Restricting \eqref{twoLists} to the fiber over $cq$ gives
$\phi_i(b_c)[t_i]=\phi_i((b_0)_{cq})$ for all $i$. Hence $b_c x=0$
and $b_c y=0$. If $h_c$ represents $c$, the latter equation is
$\ev(b_c)h_c y=0$, where $\ev$ sums coefficients. Multiply by
$h_c^{-1}$ and sum over $c$ to obtain $My=0$, as required.

Finally suppose $\gcd(M,|H|)=1$. In $H/(K_iK_j)$ write $q_i,q_j$
for the images of $t_i,t_j$ and $\bar b$ for the image of $b$.
Then $\bar b[q_i]=\bar b[q_j]$. Right multiplication by
$q_jq_i^{-1}$ leaves the coefficients of $\bar b$ invariant.
The order of this element divides $M$ since all translation
orbits have that size. It also divides $|H|$, so $q_i=q_j$.
This proves compatibility. Lemma~\ref{average} gives $|K_*|x=0$.
Since $|K_*|$ is coprime to $M$, the first assertion gives $x=0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem C]
Suppose first that the lists in \textup{(iii)} exist. Every
$\pi_Jt$ then lies in $\pi_JH$, since the projected coset meets
this subgroup. Write the list in $Ht$ as a list in $H$ multiplied
on the right by $t$. Its multiplicities and those of the first
list satisfy \eqref{twoLists} for the block maps. Apply
Lemma~\ref{coprime}.

Conversely let $b_0$ be an integral lift in \eqref{test}. The lists
of all elements of $H$ and of $Ht$ have identical block counts,
since the projected cosets equal the projected subgroups. Add $N$
copies of these uniform lists to $b_0$ and to $[t]$, respectively.
For $N$ large enough both lists have nonnegative multiplicities.
Their common length $1+N|H|$ is coprime to $|H|$.
Proposition~\ref{dual}, Theorem~\ref{magnus} and
Proposition~\ref{sharpcount} give the remaining claims.
\end{proof}

Coprimality matters. In the binary parity example on two coordinates,
take $H=\{00,11\}$ and $t=01$. Listing $00,11$ and $01,10$ gives
equal singleton counts, yet $t\notin\T_1(H)$. Here both lists
have length two, equal to $|H|$.

\subsection{Why any pair counterexample needs seven coordinates}\label{grouping}

We record a direct argument for the three-block bound
\cite[Propositions~3.3 and 9.1]{Li}. It gives a lower bound
on the number of factors that is independent of nilpotency.

\begin{proposition}\label{three}
For every finite $H\le G$ one has $\T_a(H)\le H^{[3a]}$.
\end{proposition}
\begin{proof}
It suffices to show that three point masses in quotients $H/K_i$
admitting a simultaneous signed lift are realized by one element of $H$. Indeed any set of at
most $3a$ coordinates can be partitioned into at most three tested
blocks, and maps may be repeated.

Let $P=(K_1\cap K_2)(K_1\cap K_3)(K_2\cap K_3)$. Pass to $H/P$
with kernels $K_iP/P$. They meet pairwise trivially, since, for
example, $K_1P=K_1(K_2\cap K_3)$ and $K_2P=K_2(K_1\cap K_3)$
have intersection $P$. A point matching in this quotient lifts to
a point matching the original targets. Indeed a representative
can be corrected in coordinate $i$ by an element of
$K_j\cap K_k$ without affecting the other two coordinates.
Thus assume $K_i\cap K_j=1$ for $i\ne j$.

The kernels commute pairwise since
$[K_i,K_j]\le K_i\cap K_j$ for $i\ne j$. In $H/K_*$
the targets have a common image, as in Lemma~\ref{coprime}.
Translate the targets and the lift to make this image the identity.
Restrict the lift to $K_*$, as all other cosets contribute only to
other fibers. Write
\[
       L=K_1\times K_2\times K_3,\qquad
       D=\ker(L\xrightarrow{\ \mathrm{multiply}\ } K_*).
\]
Each projection $p_i:D\to K_i$ is injective since the other two
kernels meet trivially. Its image is central in $K_i$, since any
entry of a relation is a product of elements of the other two
kernels. In particular $D$ is abelian.

The three target cosets meet pairwise by compatibility. Translate
again, within $K_*$, so that the second and third are identity
cosets. The first target can be written $uK_1=vK_1$ with
$u\in K_2$, $v\in K_3$. Then $d=((uv^{-1})^{-1},u,v^{-1})\in D$ and $p_2(d)=u$.
If $u\ne1$, choose a character $\lambda:D\to\Q/\Z$ nonzero on $d$.
For each $i$ choose representatives for the cosets of $p_i(D)$ in
$K_i$, including the identity, and define
$f_i(rp_i(e))=\lambda(e)$ on these representatives and their
translates.

For $(k_1,k_2,k_3)\in L$ the cyclic differences
\[
       f_2(k_2)-f_3(k_3),\qquad f_3(k_3)-f_1(k_1),\qquad
       f_1(k_1)-f_2(k_2)
\]
descend to functions on $K_*/K_1,K_*/K_2,K_*/K_3$, respectively.
Each ignores one factor and is invariant under $D$. Their sum
vanishes on $K_*$. On the three prescribed values it sums to
$\lambda(d)\ne0$, contradicting the common signed lift. Thus
$u=1$ and the identity matches all three targets.
\end{proof}

\section{The first failure at order one}\label{binary}

For comparison with the cubic construction we give a small
coprime-list example in class two. The class-two lower bound
also follows from the five-factor construction in \cite{Li}.

Let $D$ be the group on $\F_2^3$ with multiplication
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+yx').
\]
It has class two and exponent four. Use the six ordered pairs
$(i,j)$ of distinct indices in $\{1,2,3\}$ as coordinates.
Inside $D^6$ let $T$ consist of the tuples
\[
              (u_i,u_j+s,z_{ij})_{i\ne j}
\]
with $u\in\F_2^3$, $s\in\F_2$ and six free central bits.
The parameters are unique. The formula
\[
 \chi(u,s,z)=\sum_{i\ne j}z_{ij}+\sum_{i<j}u_i u_j+\sum_i u_i
\]
is a homomorphism to $\F_2$. Indeed the cross term in the sum
of the central entries is
$\sum_{i\ne j}(u_j+s)u'_i=\sum_{i\ne j}u_j u'_i$, exactly the
polarization of the quadratic term. The kernel $H$ is subdirect
since a spare central bit can enforce $\chi=0$.

Put $A=(1,0,0)$ and $B=(0,1,0)$ in $D$. The three constant
tuples with values $1,A,B$ all belong to $H$. A second list
consists of the three tuples with $u$ a standard basis vector
and $s=z_{ij}=0$. Each has $\chi=1$. In position $(i,j)$ the
second list has entries $A,B,1$ in the rows indexed by $i,j$ and
the remaining index, respectively. Thus both lists have the same
singleton counts. The second list lies in the unique nontrivial
coset of $H$ in $T$. Its length is odd and $H$ is a $2$-group,
so Theorem~C gives $T\le\T_1(H)$. The six free central bits
give $\gamma_2(D^6)\le T$. Corollary~\ref{bound} gives the
reverse inclusion, so $\T_1(H)=T$ has index two over $H$.
Since $H$ maps onto $D$ and lies in $D^6$, it has
class exactly two and exponent four. This proves $w(2)=2$.

\section{Turning a polynomial into a group character}\label{transfersec}

The preceding example uses a quadratic correction to a sum of
central coordinates. We give a construction in prime degree that
allows the central coordinates to be chosen one at a time.

Let $p$ be prime and let $W$ be a finite-dimensional $\F_p$-space.
For $1\le i\le n$ let $q_i:W\to U_i$ be surjective linear maps
of $\F_p$-spaces with $\bigcap_i\ker q_i=0$.
In a basis $(f_\alpha)$ of $W^*$ consider a squarefree form and
its full polarization
\begin{equation}\label{polarization}
 F=\sum_{|R|=p}d_R\prod_{\alpha\in R} f_\alpha,\qquad
 C_F=\sum_{|R|=p}d_R
 \sum_{(\alpha_1,\ldots,\alpha_p)\,\text{ordering }R}
        f_{\alpha_1}\otimes\cdots\otimes f_{\alpha_p}.
\end{equation}
There is no division by $p!$. For a $p$-linear form $L_i$ on
$U_i$, write $q_i^*L_i$ for pullback in every argument.

\begin{theorem}\label{transfer}
Suppose $C_F=\sum_i q_i^*L_i$, where the $L_i$ need not be symmetric.
Suppose also that two lists in $W$ of the same length prime to $p$
give identical multisets under $(q_i)_{i\in J}$ for every
$J\in\mathcal J_a$. If $F-\ell$, for some linear form $\ell$,
is constant on each list with different values on the two lists,
there are finite $p$-groups
\[
       H\triangleleft T\le\prod_i B_i,\qquad
       H\sd\prod_i B_i,\qquad [T:H]=p,\qquad T\le \T_a(H).
\]
The groups have class at most $p$ and exponent dividing $p^2$.
If every $L_i(v,\ldots,v)$ vanishes identically, the exponent
divides $p$. In particular the hypotheses imply $a<p$.
\end{theorem}

\begin{proof}
Use the nonunital algebra
$A_i=\bigoplus_{j=1}^{p} U_i^{\otimes j}$ with concatenation
truncated above degree $p$. Regard $L_i$ as a linear functional on
$U_i^{\otimes p}$. In the group $(1+A_i)/(1+\ker L_i)$ let
\begin{equation}\label{exps}
 s_i(v)=1+\sum_{j=1}^{p-1}\frac{v^{\otimes j}}{j!},
 \quad B_i=\langle s_i(v):v\in U_i\rangle,\quad
 s(w)=(s_i(q_i w))_i,\quad T=\langle s(w):w\in W\rangle .
\end{equation}
The subgroup $1+\ker L_i$ is central, since products of a
degree-$p$ tensor with any positive-degree term vanish.
Write $z_i(g)$ for $L_i$ applied to
the degree-$p$ term of a representative of $g_i$. The quotient
makes this scalar well defined. Commutators of elements starting
in positive degrees $r$ and $s$ start in degree at least $r+s$.
Moreover $(1+D)^p=1+D^p$ and $D^p$ is the tensor power of the
degree-one part of $D$. This proves both exponent bounds and the
class bound.

The degree-one components of $g\in T$ determine a unique $x(g)\in W$
with $g_{i,1}=q_i x(g)$, since these components add under products.
Define
\begin{equation}\label{character}
       \chi(g)=F(x(g))-\ell(x(g))-\sum_i z_i(g).
\end{equation}
For $g=s(w_1)\cdots s(w_d)$, expansion in degree $p$ gives
\begin{align}
 \sum_i z_i(g)
 &=\sum_{\substack{b_1+\cdots+b_d=p\\0\le b_j<p}}
 \frac{C_F(w_1^{[b_1]},\ldots,w_d^{[b_d]})}{\prod_j b_j!}
 \notag\\
 &=F\Bigl(\sum_jw_j\Bigr)-\sum_jF(w_j).
 \label{mixed}
\end{align}
Here $w^{[b]}$ denotes $b$ consecutive arguments. For the first
equality, sum the local contractions in the same ordered slots.
For the second, assign the $p$ distinct factors of a monomial to
arguments. For given multiplicities each assignment occurs
$\prod_j b_j!$ times in the numerator. The missing assignments
place all factors on one argument. All displayed denominators are
units in $\F_p$.

It follows that $\chi(g)=\sum_j(F-\ell)(w_j)$. Every element is
a positive word by finiteness, so concatenation proves additivity.
The two lists lifted by $s$ still have equal tested multisets.
Right multiply both lists by the inverse of any entry of the
first lifted list. This preserves all the equalities and places
the lists in $H=\ker\chi$ and $Ht$, where $t$ is any member of
the translated second list. In particular $\chi(t)\ne0$.
Consequently $[T:H]=p$ and $T=\langle H,t\rangle$. Equality on
single coordinates gives $\pi_i t\in\pi_i H$, so
$\pi_i H=\pi_iT=B_i$. Since $H$ is a $p$-group, Theorem~C gives
$t\in\T_a(H)$. This proves the inclusion for $T$.
Corollary~\ref{bound} now implies $a<p$.
\end{proof}

\subsection{One local group for the cubic construction}

Take $U=\F_3^3$, using $A,D,E$ for the three coordinate forms.
Juxtaposition of forms denotes an ordered tensor product. Put
\begin{equation}\label{cubicL}
                 L=\tfrac18(DEA+EDA-AED-EAD).
\end{equation}
The factor $1/8$ equals $-1$ in $\F_3$. It will cancel a
multiplicity of eight in the polarization calculation.

\begin{lemma}\label{local}
With $p=3$ and $L_i=L$, the group $B_i$ in \eqref{exps} is
isomorphic to $B(3,3)$. It has order $3^7$, exponent three and
class three.
\end{lemma}
\begin{proof}
An element is specified modulo $1+\ker L$ by its first two
components $v,P$ and its top scalar $z$. The multiplication is
\[
 (v,P,z)(w,R,t)=(v+w,P+R+v\otimes w,
                    z+t+L(v\otimes R+P\otimes w)).
\]
Since $L(v,v,v)=0$, the exponent divides three. The tensor
$P-\tfrac12 v^{\otimes 2}$ lies in the span of
$u\otimes w-w\otimes u$, as is seen on generators and by
multiplication. This space has dimension three, giving the upper
bound $3^{3+3+1}$ for the order.

Let $a,d,e$ be the three standard basis vectors dual to $A,D,E$.
The images of $s_i(a),s_i(d),s_i(e)$ span the first layer.
Their pair commutators span the indicated three-dimensional space
in the second layer. With $[x,y]=x^{-1}y^{-1}xy$, the commutator
$[[s_i(a),s_i(d)],s_i(e)]$ has top tensor
$ade-dae-ead+eda$, where juxtaposition now denotes tensor product
of vectors. Its contraction with $L$ is $2/8=1$ in $\F_3$.
Thus the three generators already attain the order bound, and
the class is three. The free exponent-three group on three
generators has order $3^7$ by Levi and van der Waerden \cite{LW}.
Its surjection onto $B_i$ is therefore an isomorphism. We will
use the equality
\begin{equation}\label{topscalar}
        \gamma_3(B_i)=\{(0,0,z):z\in\F_3\},
\end{equation}
which follows from the degree filtration and the triple commutator
just computed.
\end{proof}

\section{Two lists with matching pairs and different cubic values}\label{construction}

We now construct the data in Theorem~\ref{transfer} for $a=2$,
$p=3$ and $\ell=0$. There are two distinct arithmetic requirements.
Equality of the pair counts must hold over the integers. The
polarization identity is needed only over $\F_3$. We verify them
separately, using the same four choices of a binary plane.
We first work with $256$ observations, each taking values in
$\F_3^3$. Section~\ref{pairs} shows how to pair them while
preserving the required counts.

\subsection{The rows and the 256 observations}

Let $X=Y=\F_2^3$, $V=X\oplus Y$, and for $\alpha=(x,y)$ put
\[
 Q(\alpha)=x\cdot y,\qquad
 \omega(\alpha,\beta)=Q(\alpha+\beta)+Q(\alpha)+Q(\beta).
\]
We use the ordinary binary dot product, also on $V$. Set
$S=\{(x,y)\in V:y\ne0\}$ and $W=\F_3^S$ with coordinate forms
$f_\alpha$. For $b=0,1$ take the 64 rows indexed by $t\in V$
\begin{equation}\label{rows}
             R_{t,b}(\alpha)=(-1)^{t\cdot\alpha+bQ(\alpha)}
               \qquad(\alpha\in V).
\end{equation}
Write $\rho_{t,b}\in W$ for the restriction to $S$ reduced
modulo three. The lists are $(\rho_{t,0})_{t\in V}$ and
$(\rho_{t,1})_{t\in V}$. All $64$ columns of the integer rows
will be used in the counting argument.

Represent binary triples by integers from 0 to 7, with unit vectors
$1,2,4$. Addition of labels is bitwise exclusive or. Fix $d=4$ and
choose $(u,v,g)$ from the following list.
\begin{equation}\label{seeds}
           (5,7,1),\qquad (1,7,1),\qquad (2,3,2),\qquad (6,3,2).
\end{equation}
For each choice, let $I=\langle u,v\rangle\le Y$ and let $a_I\in X$
be the unique nonzero vector annihilating $I$. We have $d\notin I$
and $a_I\cdot d=1$. In $I^*$ let $r,s$ have respective values
$(0,1),(1,1)$ on the ordered basis $(u,v)$.

For $\eta\in\{0,g\}$ and a symmetric binary matrix $N$ with zero
diagonal, put
\[
          M=N+\diag(\eta),\qquad
          \sigma_M(x,y)=(x+My,y).
\]
There are eight choices of $N$. The map $\sigma_M$ preserves
$\omega$ and adds $\eta\cdot y$ to $Q(x,y)$. For $z\in V$ and
$j\in I^*$ use the formal linear combination
\[
        P_{z,j}=\sum_{w\in I}(-1)^{j(w)}
                         f_{\sigma_M(z+(0,w))}.
\]
Here $f_\alpha$ temporarily denotes a coordinate on all of $V$,
with integer coefficients kept until reduction modulo three.
For each $h\in I^*$
take the observation $q_i:W\to\F_3^3$ whose three components are
\begin{equation}\label{observations}
 \begin{split}
 A_i&=P_{(a_I,0),h+r}-P_{(a_I,0),h+r+s},\\
 D_i&=P_{(0,d),h+s},\qquad E_i=P_{(a_I,d),h}.
 \end{split}
\end{equation}
The index $i$ records the choice in \eqref{seeds} and $\eta,N,h$.
There are $4\cdot 2\cdot 8\cdot 4=256$ indices.

\begin{lemma}\label{rank}
Each $q_i$ is well defined and surjective. Together they separate
the points of $W$.
\end{lemma}
\begin{proof}
Only $w=u,v$ survive in $A_i$, with coefficients
$2(-1)^{(h+r)(w)}$. The supports of $D_i,E_i$ lie over $d+I$,
with distinct first coordinates for each second coordinate.
Thus the three supports are disjoint subsets of $S$ of sizes
$2,4,4$.

Fix $y\notin I$ and take $\eta=0$. Varying $h$ in $D_i,E_i$ and
inverting the character matrix of $I$ recovers both
$f_{(Ny,y)}$ and $f_{(Ny+a_I,y)}$ in the span of the observations.
The inversion uses only division by four. As $N$ varies, $Ny$
fills $y^\perp$ since an alternating bilinear form can be specified
arbitrarily on pairs of $y$ with the other two members of a basis.
The translate by $a_I$ fills the complement. Finally, the four
planes have nonzero labels $257,167,123,356$, respectively, where
each digit denotes one vector. Their intersection is zero, so
every $y\ne0$ is covered.
\end{proof}

\subsection{Equality of the integer counts}

\begin{lemma}\label{gram}
The two lists have identical projected multisets for each single
observation and each pair of observations.
\end{lemma}
\begin{proof}
For a fixed observation write $R=R_{t,b}$ as an integer row.
The map $w\mapsto R(\sigma_M(0,w))$ on $I$ is a character
$(-1)^{\lambda(w)}$, since $\omega$ vanishes on this plane.
All three shifts $z$ used in \eqref{observations} are orthogonal
to $(0,I)$ under $\omega$. Therefore
\[
 P_{z,j}(R)=4R(\sigma_M z)\,\mathbf 1_{\{\lambda=j\}},\qquad
 \mathbf 1_{\{\lambda=j\}}
   =\tfrac14\sum_{w\in I}(-1)^{j(w)}R(\sigma_M(0,w)).
\]
The four labels $h+r,h+r+s,h+s,h$ exhaust $I^*$.
Exactly one of $A_i(R),D_i(R),E_i(R)$ equals $4$ or $-4$,
with the others zero. Modulo three the six possible outputs are
the signed unit vectors.

For a component $C\in\{A_i,D_i,E_i\}$ let $B_C$ indicate that
it is active. This is one of the character indicators above, or
the sum of the first two for $A_i$. The indicator of output
$\pm e_C$ is, over $\Q$,
\[
                         \tfrac12 B_C \ \pm\ \tfrac18 C(R).
\]
Thus each output indicator is a fixed linear combination of the
64 columns, with coefficients independent of $b$. For either list
the Gram matrix of these columns is $64$ times the identity, by
orthogonality of the signs $(-1)^{t\cdot\alpha}$. Inner products
of output indicators count pairs of outcomes, and their squared
norms count single outcomes. Both are identical for the two lists.
\end{proof}

\subsection{Computing the polarization on the seven binary lines}

Call a triple $\{\alpha_1,\alpha_2,\alpha_3\}\subset S$ admissible
if its sum in $V$ is zero and $\sum_j Q(\alpha_j)=1$ in $\F_2$.
The three $Y$-labels are distinct and form the nonzero part of a
binary plane. Put them in increasing order $y_1,y_2,y_3$ and order
the $\alpha_j$ accordingly. Index Table~\ref{weights} by
\[
       P=y_1y_2y_3,\qquad
       m=Q(\alpha_1)+2Q(\alpha_2)+4Q(\alpha_3)\in\{1,2,4,7\}.
\]
\begin{table}[htbp]
\centering
\caption{Cubic weights $d_{P,m}$ in $\F_3$. The digits of $P$
list the three labels on a line. Each entry applies to eight
unordered triples.}\label{weights}
\begin{tabular}{c@{\qquad}rrrr}
\toprule
$P\backslash m$&1&2&4&7\\ \midrule
123&1&0&2&2\\
145&1&0&1&0\\
167&0&1&2&2\\
246&1&0&1&0\\
257&1&0&2&2\\
347&1&0&1&0\\
356&2&1&0&2\\ \bottomrule
\end{tabular}
\end{table}

Define the squarefree cubic
\begin{equation}\label{form}
      F=\sum_{\{\alpha_1,\alpha_2,\alpha_3\}\ \mathrm{admissible}}
              d_{P,m} f_{\alpha_1}f_{\alpha_2}f_{\alpha_3}.
\end{equation}
We now derive the entries of Table~\ref{weights} from \eqref{seeds}.

\begin{lemma}\label{identity}
For the local tensor \eqref{cubicL} one has
$C_F=\sum_{i=1}^{256} q_i^*L$. On the rows \eqref{rows} the values
of $F$ are $1$ for $b=0$ and $2$ for $b=1$.
\end{lemma}
\begin{proof}
First fix a choice in \eqref{seeds} and fix $\eta,N$. Expand the
four tensors for $h\in I^*$. In each term take the summation index
$w=u$ or $v$ in $A_i$, and $z\in I$ in $D_i$. Summation over $h$
forces the index in $E_i$ to be $w+z$ by character orthogonality.
Put $t'=d+z$. The labels of $A_i,D_i,E_i$ before applying $\sigma_M$
are respectively
\[
          (a_I,w),\qquad (0,t'),\qquad (a_I,w+t').
\]
They sum to zero. Their $Q$-bits after the shear, in that order, are
\begin{equation}\label{mask}
       \eta\cdot w,\qquad \eta\cdot t',\qquad
                              1+\eta\cdot(w+t').
\end{equation}
Thus every term is admissible. The factor two from $A_i$ and
the factor four from summing over $h$ cancel $1/8$. Put
$c'=(-1)^{r(w)+s(z)}$. In \eqref{cubicL} both orders with last
label $w$ contribute $+c'$ each, and both orders with last
label $t'$ contribute $-c'$ each. The orders ending in $w+t'$
contribute zero.

For fixed $P,m$, there are eight choices of the corresponding
$x_1,x_2,x_3$. Indeed $x_3=x_1+x_2$, and the prescribed bits of
\[
          x_1\cdot y_1,\quad x_2\cdot y_2,\quad
                           (x_1+x_2)\cdot(y_1+y_2)
\]
give three independent equations in six binary variables since
$y_1,y_2$ are independent. The eight alternating shears indexed
by $N$ run through these choices exactly once. A shear fixing
two independent labels would have $Ny_1=Ny_2=0$, so its
alternating form would descend to a one-dimensional quotient
and hence vanish. It suffices, therefore, to keep three integer
totals for each $P,m$, according to the last slot.

The addition rule for these totals is
\begin{equation}\label{tally}
  V_{P,m}\ \longleftarrow\ V_{P,m}
           +(-1)^{r(w)+s(z)}(\mathbf e_w-\mathbf e_{t'}).
\end{equation}
Start with zero triples. For each of the four choices, use each
$\eta=0,g$, each $w=u,v$ and each $z=0,u,v,u+v$. Sort the
labels $w,t',w+t'$ together with their bits in \eqref{mask} to
obtain $P,m$. The unit vectors in \eqref{tally} are indexed by
the sorted labels. For example, $(u,v,g)=(5,7,1)$, $\eta=0$,
$w=5$, $z=0$ gives $P=145$, $m=1$ and increment $(0,-1,1)$.
The 64 additions give the following triples, with $0$ denoting
the zero triple.
\[
\begin{array}{c|rrrr}
 P\backslash m&1&2&4&7\\ \hline
 123&(1,-2,1)&0&(2,-1,-1)&(-1,-1,2)\\
 145&(1,-2,1)&0&(1,-2,1)&0\\
 167&0&(-2,1,1)&(-1,2,-1)&(-1,-1,2)\\
 246&(1,-2,1)&0&(1,-2,1)&0\\
 257&(1,-2,1)&0&(2,-1,-1)&(-1,-1,2)\\
 347&(-2,4,-2)&0&(-2,4,-2)&0\\
 356&(-1,2,-1)&(1,1,-2)&0&(2,-1,-1)
\end{array}
\]
In every cell the three entries agree modulo three and have the
value in Table~\ref{weights}. All six orderings therefore have the
same coefficient. This proves the tensor identity.

There are $18\cdot8=144$ monomials with nonzero coefficient.
Each contributes its weight times $(-1)^b$ on a row, by the two
admissibility conditions. The sum of the displayed weights in
Table~\ref{weights} is 26, so
$F(\rho_{t,b})=8\cdot26\,(-1)^b=(-1)^b$ in $\F_3$.
\end{proof}

\subsection{Pairing the observations}\label{pairs}

The counts in Lemma~\ref{gram} concern at most two original
observations. To use two \emph{pairs} of observations we need
control of certain four-coordinate counts. We choose the pairs
so that each possible joint output is specified by a single
signed output of one of the two members.

\begin{lemma}\label{paired}
The $256$ observations can be partitioned into $128$ pairs
$\{i,i'\}$ such that $(q_i,q_{i'})$ maps $W$ onto $U^2$,
where $U=\F_3^3$. The two lists have identical integer counts
on each such pair and on every union of two such pairs.
\end{lemma}
\begin{proof}
Fix $(u,v,g)$ and $\eta$. Write $a=a_I$ and let $k\in X$ be
the unique vector with $k\cdot w=s(w)$ on $I$ and $k\cdot d=0$.
Define
\[
           \Delta=ak^{\mathsf T}+ka^{\mathsf T},\qquad
           (N,h)\longleftrightarrow(N+\Delta,h+r).
\]
The matrix $\Delta$ is symmetric with zero diagonal, and $r\ne0$,
so this is a fixed-point-free involution on the indices.

For $w\in I$ one has $\Delta w=s(w)a$ and
$\Delta(d+w)=k+s(w)a$. On the two labels $u,v$ supporting
$A_i$, the first coordinates therefore shift by $a\ne0$.
Over $d+I$ the two first coordinates for $D_i,E_i$ shift by a
vector outside $\langle a\rangle$, since $k$ is nonzero on $I$.
Thus the six component supports of $q_i,q_{i'}$ are pairwise
disjoint, proving surjectivity.

On either list write $R=R_{t,b}$ and $R(a,0)=(-1)^\alpha$.
Let $\lambda$ be the character label in Lemma~\ref{gram}
and write $\lambda+h=c r+e s$, with $c,e\in\F_2$. The output of $q_i$ is
described by
\[
 \begin{array}{ccl}
 c=1 && (-1)^{e+\alpha} e_A,\\
 c=0,\ e=1 && \text{one of } \pm e_D,\\
 c=0,\ e=0 && \text{one of } \pm e_E .
 \end{array}
\]
Indeed the two terms in $A_i$ have opposite signs, and
$\sigma_M(a,0)=(a,0)$. For $w\in I$ the partner adds $s(w)a$
to the first coordinate of $\sigma_M(0,w)$. Since $a\cdot w=0$,
this changes $\lambda$ to $\lambda+\alpha s$. Hence
\[
                  (c',e')=(c+1,e+\alpha).
\]
Exactly one member has an $A$ output. It is $-e_A$ if the other
member has a $D$ output, and $+e_A$ if the other has an $E$
output. Thus each of the eight possible joint outcomes is
specified by the position and signed value of the $D$ or $E$
output alone. A count for two pairs is now a count for two
original observations. Lemma~\ref{gram} applies.
\end{proof}

\subsection{Identifying the entire group of passing tuples}

\begin{proof}[Proof of Theorem B]
Apply Theorem~\ref{transfer} to
Lemmas~\ref{rank}, \ref{gram} and \ref{identity}, with $p=3$
and $a=2$. The list length is $64$. Denote the resulting groups
by $H_0\triangleleft T_0\le G=B^{256}$, using Lemma~\ref{local}
to identify the factors. Set
\[
 Z=\gamma_3(G),\qquad T=T_0 Z,\qquad
 \widetilde\chi(gz)=\chi(g)-\sum_{i=1}^{256} z_i
 \quad (g\in T_0,\ z\in Z).
\]
Here $Z$ consists of independent top scalars by
\eqref{topscalar}, and $z_i\in\F_3$ denotes the $i$th scalar.
Formula \eqref{character} gives $\chi(z)=-\sum_i z_i$ on
$T_0\cap Z$, since $x(z)=0$ there. Thus $\widetilde\chi$ is
well defined and is a homomorphism by centrality of $Z$.
Put $H=\ker\widetilde\chi$. We have $H_0\le H$ and
$T=HZ$ since $\widetilde\chi(Z)=\F_3$.

First use the original coordinates. Then use the $128$ pairs in
Lemma~\ref{paired} as coordinates. In both descriptions $T_0$
projects onto each factor. For a paired factor, joint surjectivity
gives all generators $(s_i(v),1)$ and $(1,s_{i'}(w))$ in its
projection. The lists lifted by $s$ and translated on the right
by $s(\rho_{0,0})^{-1}$ have matching pair counts in either
description. They lie in $H$ and $Ht$, respectively, for
\[
       t=s(\rho_{0,1})s(\rho_{0,0})^{-1},
       \qquad \widetilde\chi(t)=2-1=1.
\]
The length $64$ is coprime to $|H|$, a power of three.
Thus Theorem~C gives $t\in\T_2(H)$ in both descriptions.
Using $T=\langle H,t\rangle$ and Corollary~\ref{bound}, we obtain
\[
             T\ \le\ \T_2(H)\ \le\ H\gamma_3(G)=T .
\]
This proves \eqref{failure}. In fact a single top scalar $-1$
in any position also represents the coset $Ht$.

For each proper $J$ we can adjust $\widetilde\chi$ arbitrarily
by a top scalar in an omitted factor. Hence $\pi_JH=\pi_JT$.
In particular $H$ is subdirect, so it has class and exponent
three. The projected group contains $\pi_JZ=\gamma_3(G_J)$.
Applying Corollary~\ref{bound} in $G_J$ proves
\eqref{projection}.

Finally take $H_m=H^m$ and $T_m=T^m$, grouping copies by
coordinate. The identity $\T_2(H_m)=\T_2(H)^m$ follows in one
direction by projecting a lift to each copy. Conversely, take
one lift for each copy and assign to $(h_1,\ldots,h_m)$ the
product of its $m$ coefficients. Each marginal factors as the
tensor product of the prescribed point masses. Thus
$\T_2(H_m)=T_m$ and $\T_2(H_m)/H_m\cong(T/H)^m$.
\end{proof}

\begin{proof}[Proof of Theorem A]
Corollary~\ref{bound} gives the general upper bound and hence
$w(1)=1$. Section~\ref{binary} gives the class-two lower bound.
Theorem~B gives strict inclusion $H<\T_2(H)$ in class three.
Corollary~\ref{modular} carries these conclusions over to the
stated modulus.
\end{proof}

\section{Scope of the bounds}

For the group in Theorem~B, no single proper projection can
distinguish $H$ from $\T_2(H)$. Requiring common integer
coefficients on triples does distinguish them, by Theorem~A.
Deleting even one coordinate yields a group for which pairs
already suffice. This last property concerns the given example.

If $N$ is the least number of coordinates in \emph{any} finite
subdirect product with $H<\T_2(H)$, Proposition~\ref{three} and
Theorem~B give
\[
                         7\le N\le128.
\]
The same bounds hold under the restriction to groups of class
and exponent three. The $128$ factors are $B^2$, whereas the
description with factors $B$ uses $256$. In the direct-power
statement the number of coordinates stays fixed and the factors
grow with $m$. For $c>3$ the bounds on the order remain
$3\le w(c)\le c$ by monotonicity and Theorem~A.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}